\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.13in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}

\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}

\newcommand{\cF}{\mathcal F}

\DeclareMathOperator{\tr}{tr}

\begin{document}
\title[Gaussian experiments and rational directions]{The Geometry of Information under Addition II.\\
Gaussian Experiments, Rational Directions and Memory}
\date{Preprint, December 2026}
\begin{abstract}
For a torus source with side information and finite entropy deficit,
we determine which rational projections retain information along
the singular branches of the addition transform. On almost every
branch under the singular reference measure, one rational subspace
\(W\) gives the rank of every rational projection \(V\) by
\(R(V)=\dim(V\cap W)\). After fixed Gaussian smoothing, the real
span of \(W\) is the range of the limiting normalized Fisher matrix.
Up to translation, the active posterior converges in mean total
variation to a wrapped Gaussian of shrinking width convolved with
the uniform law on a fixed finite subgroup. We determine the entropy
intercept and the exact range of shifts for which the Gaussian can
be unwrapped. A general theorem on iterated statistical experiments
gives a Gaussian comparison on every fixed branch. For normalized
scalar weights uniformly bounded away from unit magnitude, an
available Fisher rank \(r\) can be retained exactly when the alphabet
sizes satisfy \(L_j\ge r+1\) at every level and
\(\sum_j L_j^{-2/r}<\infty\). For entropy or mutual information
budgets \(B_j\) in nats, the exact conditions are \(B_j>0\) at
every level and \(\sum_j e^{-2B_j/r}<\infty\).
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Introduction and results}

Which directions become visible when we repeatedly add two independent
copies of a torus source or observe one copy given their sum?
Part I \cite{I} assigns an integer rank to the rate of information
growth along an exceptional branch. Observing each rational quotient
with the full history gives an integer-valued supermodular function
\(R\) on rational frequency spaces. The inequalities in Part I
allow, for instance, a plane of rank one whose every line has rank
zero. Theorem~\ref{space} rules this out. On one set of branches
of full singular measure, a single rational subspace \(W\) accounts
for all the ranks by intersection.

After Gaussian smoothing two further objects describe the posterior.
A positive quadratic form on the active coordinates measures local
translations. A finite subgroup records translations that remain
indistinguishable even when the posterior concentrates. The subgroup
contributes a term to the entropy intercept and determines when
one may treat the observation as a Gaussian in Euclidean space.

For fair signs, compact-group polarization and quantitative estimates are studied in \cite{SGKW}. Compact entropy power inequalities and their stability are developed in \cite{GKSW}. In the real scalar setting Ma, Yao, Yuan and Zhang \cite[Theorems 5.1 and 6.2]{Ma} study Fisher convergence and prove conditional Gaussian limits
for the normalized Hadamard transform. Their Theorem 6.2 treats
a scalar input with independent Gaussian smoothing and a finite
fourth moment. Its mean divergence and variance statements are
along almost every fair branch, with a further average over the
preceding observations. Here the reference measure is concentrated on a fair null set. The compact quotient retains separated translates, and the subgroup indexing them contributes to the limiting entropy. The global distributional conclusion is stated in Theorem~\ref{packets} below.

For example, on a branch with \(W=\Q(1,1)\), observing \(X_1+X_2\)
has rank one although observing either coordinate separately has
rank zero. Here the subscripts denote the two coordinates of a
torus point. Formula (14) gives the limiting overlap of the
posterior with its translate in the sum coordinate.
We prove a Gaussian
comparison for every fixed sign sequence in Proposition~\ref{local}.
Its proof uses a more general theorem about iterated experiments,
Theorem~\ref{gaussian}. For the scalar designs below, Theorem~\ref{memory}
determines exactly which finite message budgets can preserve a
given rank. This last result allows us to vary the observations,
whereas the posterior theorem uses the actual addition transform.
For example, in one dimension a budget of order
\(\sqrt j(\log j)^\gamma\) symbols per level suffices exactly
when \(\gamma>1/2\), provided every level permits two symbols
and the initial Fisher information is positive.

\subsection{The process}
Write \(\T=\R/\Z\) and \(G=F\times\T^d\), where \(F\) is finite abelian. A source \((X,w)\) has conditional laws \(P_w\) given a tag \(w\). Use standard Borel tag spaces, Haar probability \(m\), natural logarithms, and assume finite deficit
\(I=\E_w D(P_w\Vert m)\). For two independent copies the children are
\[
 -:\ (X_1+X_2,(w_1,w_2)),\qquad
 +:\ (X_2,(w_1,w_2,X_1+X_2)).
\]
Their deficits are \(I-g,I+g\), where \(g=\cI(X_2;X_1+X_2\mid w_1,w_2)\) is conditional mutual information. The identity follows by the chain rule since the joint transform preserves Haar measure. At depth \(n\), denote these quantities by \(I_n,g_n\) and the posterior by \(P_{n,w}\), reusing \(w\) for the entire current tag. Expectations over tags are taken at a fixed word of signs. Total variation is half the \(L^1\) distance for densities.

Let \(\Prob\) be fair product measure on signs identified with \(\pm1\), let \(\cF_n\) record their first \(n\) values and let \(S_n\) be their sum. For \(k\ge1\) write \(y_n=k+S_n\), \(T_k=\inf\{n:y_n=0\}\) and \(E_k=\{T_k=\infty\}\). Define
\[
 \mu_k(C)=\E_{\Prob}[\ind_C y_n\ind_{\{T_k>n\}}],\qquad C\in\cF_n .
\]
Under \(\mu_k/k\) the transitions from \(y\) to \(y\pm1\) have probabilities \((y\pm1)/(2y)\). The measures increase to \(\mu\), with \(\mu|_{E_k}=\mu_k\), and heights tend to infinity almost everywhere for \(\mu\) \cite[Section 4]{I}. Set \(b=\frac12\log2\).

Throughout, \emph{almost every escaping branch} means almost every
branch for \(\mu\), equivalently for every \(\mu_k/k\).
Limits in mean over the tags are taken separately on each such
branch.

For a rational frequency space \(V\le\Q^d\), take a basis of \(V\cap\Z^d\) as rows of a quotient map. Denote the projected deficit given the entire tag by \(B_V(n)\), and include the finite coordinate in \(B_{F,V}(n)\). The latter differs by at most \(\log|F|\). Both are basis-independent. For any such projection, if \(q\) is its jump with the current tags, its two child deficits are
\[
 B^-=B-q,\qquad B^+=B+q+e,
\]
where \(e\) is the information between the second projected input and the full sum given the projected sum and both tags. In particular these deficits are fair submartingales.

\subsection{Boundary facts used below}
We specify the inputs from \cite[Theorem 1.1 and Section 4, especially Proposition 4.4]{I}. On one set of full \(\mu\)-measure,
\[
 R(V)=\lim_n\frac{B_V(n)}{bS_n}\in\Z,\qquad r=R(\Q^d).
\]
The rank increases by between zero and the dimension increment under inclusion and satisfies
\[
 R(V)+R(U)\le R(V+U)+R(V\cap U).
\]
The full ratio \(I_n/y_n\) converges to \(br\) also in \(L^1(\mu_k)\). The measure \(Q\) with density \(I_n\) on \(\cF_n\) has decomposition
\(Q=\log|\Lambda|\,\Prob+br\,\mu\),
where \(\Lambda\) is the fair terminal finite dual subgroup. The finite-coordinate deficit converges fairly almost surely to \(\log|\Lambda|\). For the trivial finite factor this quantity vanishes.

For smooth bounded-score sources the Fisher estimates there bound a \(j\)-coordinate projected deficit by \(C+j b\max(S_n,0)\), with \(C\) allowed to depend on the projection. For the full deficit use the original coordinates and add \(\log|F|\). The same bounds follow by the heat-flow inequality proved in Section~\ref{metric} and the score projection inequalities. We will also use two local estimates of \cite[Sections 2--3]{I}. On a connected torus \(g\le1/288\) implies \(I\le2g\). For a conditional source of small deficit \(D\) the minus deficit is at most \(\sqrt{2D}D\). All statements retain the original tags.

\subsection{Representation and metric}
\begin{theorem}\label{space}
For a finite-deficit tagged source on \(\mathbb T^d\), let \(B_V(n)\) be the deficit projected onto a primitive basis of the rational frequency space \(V\), given the full history, and \(R(V)\) its rank at the singular boundary. Then for almost every branch under \(\mu\) there is one rational subspace \(W\) such that \emph{simultaneously for all rational \(V\)}
\begin{equation}
      R(V)=\dim(V\cap W),\qquad \dim W=r. \tag{1}
\end{equation}
Call a line \(L\) active when \(R(L)=1\). The union of these lines together with zero recovers \(W\). 

For (2)--(4), assume an independent nondegenerate wrapped Gaussian
is added to the initial variable, with any fixed positive definite
covariance. The law before smoothing may be any empirical distribution
on the torus with arbitrary side information. Write \(J_n\) for the
mean conditional Fisher matrix of the full density, that is, the
expectation of the outer product of its log gradient at the sampled
point. Then
\begin{equation}
   J_\infty=\lim_n 2^{-S_n}J_n,\qquad
   \operatorname{ran}J_\infty=W\otimes_{\mathbb Q}\mathbb R. \tag{2}
\end{equation}
In particular its rank is exactly \(r\). For each \(U\) with \(R(U)=\dim U\) one has the finite intercept
\begin{equation}
                B_U(n)-b S_n\dim U\longrightarrow c_U(\omega)
                       \in\mathbb R. \tag{3}
\end{equation}
On the realized \(W\) the complementary conditional deficit tends to zero:
\begin{equation}
                        I_n-B_W(n)\longrightarrow0. \tag{4}
\end{equation}
For \(r=0\) interpret the active quotient as a point. The almost-everywhere assertions refer to \(\mu\).

\end{theorem}
\section{A rational line with large projected deficit}
The first step finds a line from the law at a single node. Its
frequency may be arbitrarily large and may change with the node.
Section 3 explains why this suffices to find a line at the boundary.
\begin{lemma}\label{line}
Fix \(d\ge1\) and \(M\ge0\). If a tagged source on \(\T^d\) has deficit \(x\) and jump at most \(M\), some primitive character line has mean projected deficit at least \(c_{d,M}x-C_{d,M}\), with positive first constant.

\end{lemma}
\begin{proof} For a pair of tags write \(f,h\) for the densities and \(p\) for their convolution. The mean over both tags of the two nonnegative differences \(D(f)-D(p),D(h)-D(p)\) is \(M\) or less for each, where \(D\) is divergence from Haar. Their sum dominates \(|D(f)-D(h)|\). Choose a first tag for which the conditional mean of the sum is at most \(4(M+1)\). Then \(|D(f)-x|\le4(M+1)\). Fix a second tag with the sum at most \(8(M+1)\).

For independent draws \(X,Y\) with these densities, \(\log(f(X)/p(X+Y))\) has mean \(D(f)-D(p)\) and the exponential of its negative has expectation at most one by integrating first in \(X\). Hence its absolute first moment is at most \(8(M+1)+2\), and likewise for \(h\). Subtraction and independence show that \(\log f(X),\log h(Y),\log p(X+Y)\) all have mean absolute deviations from \(x\) bounded in terms of \(M\) alone. Thus for a constant \(C\) depending only on \(M\), each lies in \([x-C,x+C]\) with probability at least .99. Let \(E\) be the corresponding \(p\)-level set. There is a compact subset \(B\) of the \(f\)-level set of \(f\)-mass at least .8 on which \(\Pr_Y(z+Y\in E)\ge.9\) for every \(z\) in \(B\). This follows by Markov and inner regularity. Its Haar volume is comparable to \(e^{-x}\), with constants depending on \(M\).

For two members of \(B\) the two tests have common \(h\)-mass at least .79 inside the \(h\)-level set. Hence \(1_E*1_{-E}\) at their difference is at least \(.79 e^{-x-C}\). Integration gives \(|B-B|\le C_M |B|\), with bars on torus sets denoting Haar measure.

We need the bound \(|3B-2B|\le C_{d,M}|B|\).
Let \(A_N\subset(\Z/N\Z)^d\) index the cells of a mesh of width
\(1/N\) meeting \(B\). Compactness gives
\(|A_N|/N^d\to|B|\) and
\(\limsup_N |A_N-A_N|/N^d\le |B-B|\), since the cells for
the differences lie in a shrinking neighbourhood of \(B-B\).
Apply the finite Pl\"unnecke--Ruzsa inequality
\cite[Corollary 6.29]{TV} with initial set \(A_N\) and summand
\(-A_N\). This gives \(|3A_N-2A_N|\le C_M|A_N|\) for all
sufficiently large \(N\). The corresponding translates of
\([-2/N,3/N]^d\) cover \(3B-2B\), proving the bound.

Now take a maximal disjoint packing of translates of \(B\) by
elements of \(2(B-B)\). Its centres \(F\) number at most
\(C_{d,M}\). Then \(2(B-B)\subset F+(B-B)\). Iterating gives
\(m(B-B)\subset (m-1)F+(B-B)\). Counting multiplicities of
the centres gives
\[
                 |m(B-B)|\le (m+1)^{C_{d,M}}C_M |B|.
\]
For \(x\) sufficiently large take \(m=\lfloor e^{c x}\rfloor\) with \(c\) small enough that the right side is at most 1/2. With \(u=1_B/|B|\), the \(m\)-fold convolution of \(u\) is supported on a translate of this set. By Cauchy--Schwarz and Parseval,
\[
 1\le\sum_{\chi\ne1}|\widehat u(\chi)|^{2m}
 \le |B|^{-1}\max_{\chi\ne1}|\widehat u(\chi)|^{2m-2}.
\]
Thus a nonconstant character has modulus deficit \(O_M((1+x)/m)\). After rotation all but \(o_{d,M}(1)\) of the uniform \(B\) law projects into an arc of length \(O(m^{-1/4})\), by the cosine inequality. The same arc has \(f\)-mass at least .7 by the bounded density ratio on \(B\). Binary data processing against Haar gives projected deficit at least \(c' x-O(1)\). Passing to the primitive character can only increase deficit.

Finally, for this fixed character, the mean deficit difference between the chosen first tag and a random partner is bounded by \(4(M+1)\). Indeed the absolute difference is at most the sum of the two projected jumps for the pair, each bounded by the original corresponding mutual information by data processing. This proves the claimed mean estimate. Bounded \(x\) is absorbed into the additive constant.

\end{proof}

\section{From prefix-dependent lines to one subspace}
First suppose the initial source has the smoothness and bounded-score assumptions of \cite{I}. Work under the probability \(\mu_k/k\). The proof of the no-intermediate-slope lemma in \cite[Section 4]{I} gives
\[
  \sum_{y_n\ge2}\frac{(g_n-I_n/y_n)^2}{(y_n-1)^2}<\infty,
  \qquad \sum_n y_n^{-2}=\infty .
\]
Here the first sum runs over times. Thus on almost every escaping branch there is a subsequence with \(g_n\to br\). The jumps of all projected sources with their full old tags are bounded by \(g_n\), since projection of the two operands and their sum is data processing.

Indeed for the full ratio the difference between its current
value and its minus-child value is
\((g_n-I_n/y_n)/(y_n-1)\) when \(y_n\ge2\). The conditional
probability of that child is at least \(1/4\), so the square
summability of the ratio increments in Part I gives the first
series above.

For any rational line \(L\) and any prefix surviving to time \(n\) at positive height \(y\),
\begin{equation}
         B_L(n)\le b y\,\mathbb E_{\mu_k/k}[R(L)\mid\mathcal F_n]+C_k. \tag{5}
\end{equation}
The constant is uniform over lines. Indeed, under the fair continuation stop the submartingale \(B_L\) at the first subsequent hit of height zero or depth \(N\). On hitting zero its value is bounded by the full Fisher bound at \(S=-k\), independent of \(L\). On survival the conditional expectation is \(y\) times the changed-measure expectation of \(B_L(N)/y_N\). These ratios are uniformly bounded by the full score bound, and converge to \(bR(L)\) for every \(L\) simultaneously. This proves (5). In particular one may select \(L\) after observing the prefix.

Fix rational \(V\). On \(R(V)>0\), the subsequence just obtained has \(B_V(n)\gtrsim y_n\) and bounded jump. By Lemma~\ref{line} there is some rational line \(L_n\subseteq V\) with \(B_{L_n}(n)\ge c y_n\) there for large \(n\). By (5) the conditional probability of the \emph{fixed event}
\[
                  \{\exists L\subseteq V:\ R(L)=1\}
\]
is bounded below by a positive constant on this subsequence. Conditional probabilities converge to the indicator of the event. Consequently every \(V\) of positive rank contains an active line, simultaneously by countability. This is the step that rules out loss of rank through a sequence of ever-changing directions.

The span \(W\) of active lines has full rank on itself by supermodularity. If \(\dim W<r\), a rational complement has positive rank by the flag increment bound, a contradiction. For any \(V\), let \(W_V\) span its active lines. Then \(R(W_V)=\dim W_V\). For any complement \(V_0\) of \(W_V\) inside \(V\), we have \(R(V_0)=0\), since a positive rank would give an active line outside \(W_V\). Thus \(R(V)\le R(V_0)+\dim W_V=\dim W_V\), and monotonicity gives equality. All lines in \(W\) are active by the increment bound. This proves (1).

For arbitrary finite deficit, add independent wrapped Gaussians of covariances decreasing to zero, chosen as in \cite{I} with summable initial deficit losses. Full-history projection deficits satisfy \(0\le B_V-B_{V,i}\le I-I_i\) at every node, by the approximation argument in \cite[Section 4]{I}. Indeed the entire smoothed transform is obtained by adding independent transformed noises to both output and history. The information lost by projecting to a smaller output cannot exceed the deficit lost on the full output, by the conditional chain rule and data processing on the complementary fibre. By the boundary decomposition the integral of the nonnegative full rank difference, multiplied by \(b\), is at most the initial loss. Here the fair part is zero on a torus, and in the mixed case the fair terminal deficit of the smoothed process cannot exceed the original one by pointwise domination. By integrality and summability the full ranks agree eventually almost everywhere, so the entire projected rank functions agree eventually on the same set. This proves (1) without regularity.

\section{A summable half-bit estimate}
To obtain a finite intercept we need the error in the circle
increment estimate of \cite[Section 4]{I} to be summable along
the escaping walk.
\begin{lemma} For some absolute positive constants \(c,C\), on a circle source with mean deficit \(x\) and independent tag deficits \(A,B\),
\begin{equation}
      g\ge b+c\mathbb E\Psi(A-B)-Ce^{-cx},
           \qquad \Psi(v)=\sqrt{1+v^2}-1 . \tag{6}
\end{equation}
\end{lemma}
\begin{proof} Here and below constants can decrease or increase from line to line.

For a fixed pair let \(\gamma\) be the output differential entropy minus the mean of the input differential entropies. If \(|A-B|\ge2\), use \(\gamma\ge |A-B|/2\), which proves the desired pair bound with a sufficiently small \(c\) and no error. Otherwise use symmetric decreasing rearrangement. By the compact Riesz--Sobolev inequality \cite{CI} integrated over level sets, the rearranged convolution majorizes the original convolution. Convexity of \(x\log x\) shows that the output entropy cannot increase. Put \(a=\min(A,B)\) and let \(v_i\) be the two tail masses off the arc \([-1/8,1/8]\). For the event of two core draws use the supporting plane of
\(F(s,t)=\tfrac12\log(e^{2s}+e^{2t})\)
at \((-A,-B)\) as lower bound by the real entropy power inequality (EPI), since there is no wrap on the sum of the core arcs. The two slopes are bounded below by an absolute positive constant and sum to one. In expectation over all draws the supporting plane applied to the two conditional entropies costs at most \(h(v_1)+h(v_2)\) below \(F(-A,-B)\), with \(h\) binary entropy, since each split loses exactly that entropy.

On a tail event one can improve this estimate. Each conditional entropy is at most zero, and conditional on tail \(i\) its value is at least \(\log(v_i/4)\), by the rearranged density bound. If only \(i\) is in its tail and the other is in its core, the latter entropy is at most \(-a+h(v_j)-v_j\log(v_j/4)\) provided the right side is negative, by solving for core entropy and dividing by \(1-v_j\). Thus it is at most \(-a+O(1)\) in all cases. The convolution entropy is at least the tail entropy. Subtracting the plane, whose intercept is bounded by \(b\), gives improvement at least \(c a-C-\log(1/v_i)\). On two tails use at least the plane minus \(b\), by the maximum bound. If both tail masses exceed 1/2, or even one exceeds 1/2, apply instead the direct bound
\[
             \gamma\ge v_i B_j+v_i\log(v_i/4)+(B_i-B_j)/2
\]
where \((B_1,B_2)=(A,B)\), by discarding the other density on tail \(i\) and discarding the first on the core. This is more than sufficient for large \(a\). For bounded \(a\) increase the constant in the error. Hence when both masses are at most 1/2, averaging the improvements gives
\[
 \gamma\ge b+\tfrac12\log\cosh(A-B)
          +\sum_i v_i\big(c a-C\log(e/v_i)\big).
\]
Indeed the single-tail event has probability \(v_i(1-v_j)\), with \(1-v_j\ge1/2\), and the two-tail error is at most \(bv_1v_2\). The entropy loss of the split is at most \(\sum_i v_i\log(e/v_i)\). These inequalities give the displayed estimate also when a tail is empty, by continuity. Since \(\frac12\log\cosh u\ge c\Psi(u)\) for \(|u|\le2\) by the Taylor expansion and compactness, it remains to minimize the two scalar terms. Each last summand is bounded below by \(-C'e^{-c'a}\) by minimization. This proves the pair estimate with error \(Ce^{-c\min(A,B)}\) restricted to \(|A-B|<2\).

For the mean estimate, the error on \(\min(A,B)\ge x/2\) is exponentially small. The remaining error is at most \(2C\Pr(A<x/2)\). Conditional Jensen gives \(\mathbb E\Psi(A-B)\ge\mathbb E\Psi(A-x)\ge\Psi(x/2)\Pr(A<x/2)\). Absorb the error into half the positive term when \(x\) is large, enlarging the exponential constant on the bounded interval. This proves (6).

\end{proof}

\section{The intercept and the complementary quotient}
Fix \(U\) of dimension \(j\). In a unimodular basis adapted to \(U\), set \(q_n=B_U(n)-B_U(n-)\), where the minus denotes the immediate minus child, and write \(e\) for the extra information transmitted by the full sum beyond the projected sum in the plus child. The children have deficits \(B_U-q_n\) and \(B_U+q_n+e\). In particular \(e\ge0\). On \(R(U)=j\) all \(j\) successive conditional deficits on the flag are eventually at least \(b y_n/2\). Conditioning on both input prefixes when adding each coordinate and using (6) gives
\begin{equation}
                     q_n\ge jb-C_j e^{-c y_n}. \tag{7}
\end{equation}
Choose \(C_{k,U}\) so \(Z_n=C_{k,U}+jby_n-B_U(n)\ge0\) by the score bound. Under \(\mu_k/k\) its conditional drift is exactly
\[
              (jb-q_n)/y_n-\frac{y_n+1}{2y_n} e .
\]
After a deterministic starting time, stop if the flag lower bounds used in (7) first fail. Until stopping the positive drift is summable in expectation. The expected visits to height \(y\) are at most \(2y\), since the killed fair Green function from \(k\) to \(y\) is \(2\min(k,y)\) and the density ratio is \(y/k\). The fair formula follows by first hitting \(y\) and then using the geometric return probability. A nonnegative process with summable expected positive drift converges to a finite limit, by adding the conditional expectation of the future drift majorant. Take the union over starting times. This proves (3). The expected sum of the negative parts of the stopped conditional drifts is bounded by the initial expectation plus the sum of their expected positive parts. On tails without a stop this proves \(e\to0\), since \((y_n+1)/(2y_n)\ge1/2\) and the upper error in \((jb-q_n)/y_n\) is summable. The actual increments of the converging process then imply \(q_n\to jb\) for both possible signs.

Fix the event \(W=U\). Complete \(U\) to a primitive basis and write \(D_n=I_n-B_U(n)\) for the residual conditional torus deficit. This is the same two-child accounting as the quotient-error formula, now on the connected residual fibre. Its children sum to \(2D_n-e\), and the minus child satisfies
\[
              D_n^-\le D_n-g_{\rm fib},\qquad
              g_n-q_n=D_n-D_n^- .
\]
Here \(g_{\rm fib}\) is the jump with the two individual \(U\) coordinates revealed. Along the subsequence of Section 3, \(g_n\to jb\), so \(g_{\rm fib}\to0\). The sharp local inverse of \cite{I} has only the trivial dual subgroup available on a connected group, so \(D_n\to0\) on this subsequence.

To pass from this subsequence to all depths, use
\(D^-\le\sqrt{2D}D\) on the conditional fibre and \(D^+\le2D\).
For \(D\le d_0\) the fair mean of the two square roots is at most
\(\lambda\sqrt D\), where
\(\lambda=((2d_0)^{1/4}+\sqrt2)/2<1\) for sufficiently small \(d_0\).
Fix \(Y\) with \((1+1/Y)\lambda<1\). Under \(\mu_k/k\),
\(\sqrt{D_n}\) is therefore a supermartingale until exit from
\(\{D_n\le d_0,\ y_n\ge Y\}\).

Fix a deterministic starting time and \(0<\delta<d_0\).
From the first subsequent visit to \(D_n\le 2^{-2i}\) with
\(y_n\ge Y\), stop at \(D_n\ge\delta\) or \(y_n<Y\).
For \(2^{-2i}<\delta\), optional stopping at bounded horizons
and then passage to the limit bound the probability of reaching
the deficit threshold first by \(2^{-i}/\sqrt\delta\).
Apply Borel--Cantelli for every starting time and a countable
sequence \(\delta\downarrow0\). On the event in question there
is a starting time after which the height stays above \(Y\),
and the subsequence supplies every sufficiently small starting
deficit. Hence \(D_n\to0\), proving (4). Since
\(0\le g_n-q_n=D_n-D_n^-\le D_n\), we also have \(g_n\to br\).

\section{The normalized Fisher matrix}
\label{metric}

Use \(t_n=2^{-S_n/2}\). The score of a sum is the conditional expectation of the average of the two scores. The plus score is the difference of the two scores. Independence and zero mean therefore show that \(t_n^2 J_n\) decreases in the positive semidefinite order. Work in a fixed integral coordinate system with \(W\) the first \(r\) frequency directions. Every conditional law at a node is a mixture of translates of a wrapped Gaussian of covariance \(t_n^2\Sigma\), with \(\Sigma\) the initial noise covariance. To see this, condition further on the original clean inputs and on the earlier real Gaussian outputs before reduction. In the two-copy transform, sum noise has covariance twice the old one and the residual second noise given the sum has half the old covariance. Equivalently use orthogonal projection of the Gaussian block onto the orthogonal complement of earlier rows, recursively at each sign. Forgetting the extra data leaves a mixture. Thus in any fixed coordinate system the conditional score multiplied by \(t_n\) has all moments bounded uniformly, and the density's derivatives of order \(j\) have \(L^1\) norm \(O_j(t_n^{-j})\). This follows by conditioning the ordinary Gaussian derivative ratios, including on the wrapping. The same holds for marginal densities.

By (4) and Pinsker the full density is within mean \(o(1)\) in \(L^1\) of its first \(r\) coordinates times uniform noise. In a complementary direction take the difference quotient at step \(\delta t_n\). Taylor's formula and the second derivative bound give
\[
      t_n\,\mathbb E\|\partial f\|_1
                 \le o(1)/\delta+O(\delta).
\]
Send \(n\) and then \(\delta^{-1}\) to infinity. The bounded fourth moment now forces the normalized Fisher energy to vanish there. This gives containment of the range in \(W\).

For the other direction, the mean deficit \(B\) of a smooth tagged torus law in \(j\) dimensions with mean Fisher matrix \(J\) satisfies
\[
                     B\le C_j+\tfrac12\log\det(I+J).
\]
Indeed add wrapped Gaussian noise of covariance \(M=(I+J)^{-1}\). Along this heat flow the loss is at most \(\operatorname{tr}(MJ)/2\) by differentiation and integration by parts, since the smoothed score is a conditional expectation. The output density is bounded by \(C_j/\sqrt{\det M}\) by the periodized Gaussian formula and \(M\preceq I\). These estimates also hold after averaging the tags. Apply the inequality to the active projection. Its Fisher matrix is bounded above by the corresponding principal block of the full matrix by conditional expectation. By (3), \(B=r\log(1/t_n)+O_\omega(1)\). Thus the determinant of \(t_n^2(I+J_{n,\mathrm{block}})\) stays bounded below by a strictly positive branch-dependent constant. This gives full rank there. Under undoing the coordinate change the score transforms as a covector, so the resulting range is exactly the original frequency space \(W\), proving (2).

\section{Gaussian experiments and sharp memory thresholds}

We have identified a limit of Fisher matrices on escaping branches.
To give that limit a statistical interpretation we first allow a
general replication rule. Throughout this section \(S_n\) in the
replication model denotes a score. We return to sign heights in
the final subsection. Equations (E1)--(E7) concern the general model.

\subsection{Replication and observation}

Composing a statistical experiment with a randomized observation may destroy information. Repeating this operation indefinitely raises two questions. Does the parameter dependence of the remaining experiment have a simple form? How many output symbols per level are needed to retain a prescribed number of directions? We obtain both answers from the total loss of Fisher information along a single consistent sequence of observations. Jain, Koehler, Liu and Mossel \cite[Section 3 and Appendix D]{JKLM}
already use Gaussian approximation of a scalar posterior mean
in quadratic Wasserstein distance and an entropy lower bound for
its quantization. They vary the noise towards the reconstruction
threshold on a broadcasting tree. Here the sequence of kernels is
fixed. We compare whole local experiments in both directions
and ask which ranks can survive a varying alphabet budget.

The score projection formula is classical \cite[Sections 3 and 5]{Pollard}.
For related uses of Fisher information under communication constraints
see Barnes, Han and \"Ozg\"ur \cite[Lemmas 1--2 and Theorem 2]{BHO}.
Our formulation permits arbitrary kernels between consecutive levels,
including kernels that discard most of the data. At a fixed earlier
level the independent inputs admit a local asymptotic normality
argument, a method described in \cite[Chapter 7]{vdV}. We prove
the required likelihood expansion below for the entire triangular
array. Moving the earlier level forward makes the remaining
information loss uniformly small.

Let \(\mathcal E_0=(P_{0,h}:h\in\mathbb R^p)\) be a statistical experiment on a standard Borel space, differentiable in quadratic mean at zero. It suffices to define the initial experiment near zero provided the parameter sets are restricted to depths where every required leaf parameter belongs to that neighborhood. Let \(S_0\) be its score at zero and \(J_0=\mathbb E_0 S_0S_0^t\) its finite Fisher matrix. Our convention includes singular mass \(o(\|u\|^2)\) relative to \(P_{0,0}\) and
\[
 \left\|\sqrt{dP_{0,u}^{ac}/dP_{0,0}}-1-u^tS_0/2\right\|_2=o(\|u\|).
\]

All output spaces are standard Borel. At step \(n+1\), fix real \(p\times p\) matrices \(A_{n,i}\), observe independent copies of \(\mathcal E_n\) at local parameters \(A_{n,i}h\) and pass their tuple through \emph{any} parameter-independent Markov kernel \(K_n\). The resulting family is denoted by \(\mathcal E_{n+1}\). The number of copies is finite and may change with the step. The input designs satisfy
\begin{equation}
                \sum_i A_{n,i}^t A_{n,i}=\sum_i A_{n,i} A_{n,i}^t=1_p. \tag{E1}
\end{equation}
The right side denotes the identity matrix. Scalar weights whose squares sum to one, signed weights, and scalar weights times orthogonal rotations are examples. For fixed \(m<n\), write \(B_v\) for the products of matrices taking the top parameter at \(n\) to the parameters of the independent depth-\(m\) copies. Assume
\begin{equation}
           \max_v\|B_v\|_{\rm op}\longrightarrow0
                    \quad(n\to\infty)\quad\text{for each fixed }m. \tag{E2}
\end{equation}
The kernel sequence is fixed as levels are added. It can discard information permanently, randomize, quantize, or leave the tuple untouched.

\begin{theorem}\label{gaussian} On every compact parameter set, in Le Cam distance,
\begin{equation}
           \Delta\big(\mathcal E_n,\{N(J_nh,J_n):h\in K\}\big)\to0, \tag{E3}
\end{equation}
where the first experiment is also restricted to \(K\), and \(J_n\) is its actual Fisher matrix at zero. Singular Gaussian laws are allowed. The score is asymptotically sufficient. Its null distribution approaches \(N(0,J_n)\) in quadratic Wasserstein distance. The ordered eigenvalues of \(J_n\) converge, although the eigenspaces can rotate. For scalar weights the matrices converge in positive semidefinite order to \(J_\infty\), and (E3) holds with \(J_\infty\) in place of \(J_n\).

\end{theorem}
Le Cam distance here means the maximum of the two minimal uniform total variation errors for simulating one family from the other by a parameter-independent randomized transformation. We take the infimum over Markov kernels in each direction and the supremum of the total variation error over the parameter set before taking this infimum. Thus the conclusion controls all decision procedures with losses in \([0,1]\), simultaneously. An experiment at a fixed point of this replication and observation rule with (E2) is equivalent on compact sets to a Gaussian shift, including the trivial shift. The same holds for a periodic orbit, step by step.

\subsection{The information lost above a cutoff}
Products and parameter-independent observations preserve quadratic mean differentiability. For the latter, under the null joint law of input and output, the square root of the output likelihood from the dominated part is the conditional \(L^2\)-norm of the input square root. This norm map is a contraction in \(L^2\) by the reverse triangle inequality. At 1, its directional derivative is conditional expectation. For each fixed score direction this follows from differentiation of the squared norm and domination of the difference quotient by the conditional root second moment. Compactness of the unit sphere gives the uniform statement in finite dimension. The portion of singular mass that stays singular is still \(o(\|u\|^2)\). The portion that becomes dominated changes square roots by \(o(\|u\|)\) in Hellinger norm. For finite products expand the tensor product of the square roots. Thus
\[
 S_{n+1}=\mathbb E_0[\sum_i A_{n,i}^t S_{n,i}\mid \text{output}],\quad
 J_{n+1}\preceq\sum_i A_{n,i}^t J_n A_{n,i}.
\]
The scores are centered and the copies independent at zero. The trace is nonincreasing by (E1). In fact the sum of the largest \(k\) eigenvalues is nonincreasing. Indeed for a rank-\(k\) projection \(P\), the matrix \(\sum A_i P A_i^t\) lies between zero and the identity and has trace \(k\). Apply the variational principle. For scalar weights the right hand side is \(J_n\) itself.

Realize the entire upper part of the tree from the independent level-\(m\) copies, including the kernel randomness. Set
\[
 T_{m,n}=\sum_v B_v^t S_{m,v},\qquad C_{m,n}=\sum_v B_v^t J_m B_v .
\]
Under this coupling,
\begin{equation}
 \begin{aligned}
 S_n&=\mathbb E_0[T_{m,n}\mid\text{final output}],\\
 \mathbb E_0\|T_{m,n}-S_n\|^2
       &=\operatorname{tr}J_m-\operatorname{tr}J_n\le \delta_m.
 \end{aligned}\tag{E4}
\end{equation}
Here \(\delta_m=\operatorname{tr}J_m-\lim_j\operatorname{tr}J_j\)
tends to zero as \(m\to\infty\), uniformly bounding the loss
over all \(n>m\). Indeed (E1) iterates over paths, giving
\(\tr C_{m,n}=\tr J_m\). The conditional covariance identity
gives \(C_{m,n}-J_n\succeq0\) and (E4).

For fixed \(m\), put \(b_n=\max_v\|B_v\|_{\rm op}\).
Since \(\sum_v\|B_v\|_{\rm op}^2\le p\), the Lindeberg sum at
threshold \(\epsilon>0\) is at most
\[
 p\,\E_0\big[\|S_m\|^2\ind_{\{\|S_m\|>\epsilon/b_n\}}\big]\to0 .
\]
Along any subsequence with \(C_{m,n}\to C\), the null law of
\(T_{m,n}\) tends to \(N(0,C)\) with convergence of second moments.
Thus its quadratic Wasserstein distance to \(N(0,C_{m,n})\)
tends to zero by compactness of the covariance matrices.
Couple \(N(0,J_n)\) to \(N(0,C_{m,n})\) by adding independent
Gaussian noise of covariance \(C_{m,n}-J_n\). By (E4) and the
triangle inequality the upper limit of the distance from the
null score to \(N(0,J_n)\) is at most \(2\sqrt{\delta_m}\).
Let \(m\to\infty\).

\subsection{From scores to experiments}
We prove the uniform comparison of experiments in Theorem~\ref{gaussian}. For fixed \(m\), write \(Q_{m,n,h}\) for the product input law above the cutoff and \(L_{m,n,h}\) for its dominated likelihood under the null. Put
\[
 f_M(t)=\min(M,e^t),\qquad
 g_M(h,z,J)=f_M(h^tz-h^tJh/2).
\]
For \(M>1\), \(f_M\) is \(M\)-Lipschitz. On any ball of radius \(R\),
\begin{equation}
 \limsup_n\sup_{\|h\|\le R}
 \mathbb E_0|L_{m,n,h}-g_M(h,T_{m,n},C_{m,n})|\le C_R/M . \tag{E5}
\end{equation}
Here \(C_R\) can be taken as \(\exp(R^2\operatorname{tr}J_0)\), independent of the fixed cutoff. Singular mass tends uniformly to zero.

For a proof take any sequence \(h=h_n\) in that ball. With \(u_v=B_v h\), we have \(\sum\|u_v\|^2\le R^2\), \(\max\|u_v\|\to0\). Write \(a_v=\sqrt{L_v}-1\) for the level-\(m\) one-copy likelihoods. Quadratic mean differentiability gives \(\sum\mathbb E(a_v-u_v^t S_{m,v}/2)^2=o(1)\). Also \(2\mathbb E a_v=-\mathbb E a_v^2-\text{singular mass}_v\). The singular masses sum to \(o(1)\). Lindeberg gives \(\max|a_v|=o_P(1)\) and \(\sum a_v^2=h^t C_{m,n}h/4+o_P(1)\), by truncating the linear array at any small fixed level before taking variances. Centered remainder sums are \(o_P(1)\) by independence. Expanding \(2\sum\log(1+a_v)\) therefore gives \(h^t T_{m,n}-h^tC_{m,n}h/2+o_P(1)\), allowing likelihood zero on an event of probability tending to zero. On subsequences where \(h^tC_{m,n}h\) converges, the likelihood tends in law to a mean-one lognormal, possibly constant, of second moment at most \(C_R\). Its expectation tends to 1 as well. Thus the clipping error in expectation is bounded in the limit by \(C_R/M\), and the clipped log expansion has vanishing \(L^1\) error by boundedness. This proves (E5) uniformly.

Push (E5) through the kernel. Conditional expectation contracts \(L^1\), and (E4) bounds the additional error of replacing the input score and covariance by the output ones by
\(M(R\sqrt{\delta_m}+R^2\delta_m/2)\).
Any singular mass of the input that becomes dominated adds at most the initial singular mass. Take \(n\to\infty\), then \(m\to\infty\) at fixed \(M\). Thus (E5) holds for the output likelihood with \(S_n,J_n\). To see the sufficiency assertion, let \(L\) be the dominated part of this likelihood and \(g=g_M(h,S_n,J_n)\). Resampling from the conditional null law given the score gives the dominated density \(\E_0[L\mid S_n]\) for this part. Its error is at most
\[
  \E_0|L-\E_0[L\mid S_n]|
       \le 2\E_0|L-g|.
\]
The remaining mass costs at most its probability. Take the upper limit in \(n\), then let \(M\to\infty\). A fixed measurable version of the score may be defined arbitrarily off a set of full null probability.

Couple the null score to \(Z_n\sim N(0,J_n)\) in quadratic transport and lift the coupling to the full output under the null. The Gaussian likelihood is exactly \(\exp(h^t Z_n-h^tJ_nh/2)\) even at singular covariance. By (E5), the Lipschitz bound and Gaussian truncation, the expected absolute difference of the likelihoods in this coupling tends uniformly to zero. Indeed tilt the joint null coupling once by the output likelihood and once by the Gaussian likelihood. The two finite measures differ in total variation by at most the expected absolute likelihood difference. Their marginals give, in one direction, the output law passed through the conditional Gaussian kernel and, in the other, the Gaussian law passed through the conditional output kernel, up to the vanishing singular mass. These kernels exist on standard Borel spaces and are independent of \(h\). This proves (E3). For a converging sequence of matrices one may similarly couple the Gaussian null scores by applying the two square roots to the same standard normal and compare the likelihoods. This avoids comparing the Gaussian laws in the same coordinates by total variation at a change of rank.

\subsection{Why the hypotheses matter}
For universal validity over starting experiments and kernels, diffusion of the individual designs matters. If (E2) fails at a fixed \(m\), use identity kernels, starting with a product of fair signs tilted by the exponential of their linear statistic with the canonical log partition. Failure at \(m\) implies failure at 0, since for fixed \(m\) the finitely many level-zero products below any cutoff node preserve the sum of squared lengths. Along a subsequence some individual row coefficient of the scalar projected score stays bounded away from zero in a fixed unit direction (take a convergent subsequence of directions). The null projected score has variance 1 and fourth moment \(3-2\sum c_i^4\) for the resulting scalar coefficients. It is uniformly subgaussian. Thus the score conclusion fails. The experiment conclusion also fails on a suitable two-point parameter set. The affinity at displacement \(t\) is the product of \(\cosh(tc_i/2)/\sqrt{\cosh(tc_i)}\), whose log is \(-t^2/8+(7/192)t^4\sum c_i^4+O(t^6)\) uniformly for small \(t\). This differs from the Gaussian affinity by a fixed amount. Affinity is nondecreasing under observation and continuous under total variation.

A different kernel family for each final horizon can also violate (E3). Keep the entire Gaussian sample until the last step and transmit only the sign of its normalized sum. The output experiment is the same nontrivial binary probit experiment at every horizon. It cannot simulate a Gaussian shift on three distinct parameter values. Its three measures have affine span of dimension at most one, a closed restriction under total variation approximation by images of that same experiment, whereas three distinct Gaussian translates are linearly independent. This illustrates why (E4) needs a common history or a uniform substitute.

\subsection{How many directions survive finite messages?}
At level \(j\) take any finite number of copies and scalar designs
\(A_{j-1,i}=a_{ji}1_p\), with \(\sum_i a_{ji}^2=1\).
Assume \(\max_i |a_{ji}|\le\theta<1\) for all sufficiently large
\(j\). The arities need not be bounded and the signs may vary.
These assumptions imply (E2). For positive integers \(L_j\), at step \(j\ge1\) require an alphabet of at most \(L_j\) symbols. The root at each level uses one kernel on independent copies of the previous experiment. Let \(1\le r\le\operatorname{rank}J_0\).

\begin{theorem}\label{memory}
There is a sequence of observation kernels with
\(\operatorname{rank}J_\infty\ge r\) under the alphabet budgets
if and only if
\begin{equation}
 \boxed{\quad L_j\ge r+1\ \text{for every }j,\qquad
       \sum_{j\ge1} L_j^{-2/r}<\infty .\quad} \tag{E6}
\end{equation}
There are two further versions. In place of a cardinality limit
impose either a bound \(H_0(M_j)\le B_j\) on the entropy of a
discrete message, or just
\[
 I_0((M_{j-1,i})_i;M_j)\le B_j
\]
on the information transmitted by the randomized kernel. Here
\(M_{0,i}\) are the original observations, the subscript refers
to the null law, and the latter version permits standard Borel
messages. For either version, with finite budgets in nats, the
exact criterion for the same rank is
\begin{equation}
 B_j>0\ \text{for every }j,\qquad
 \sum_j e^{-2B_j/r}<\infty. \tag{E7}
\end{equation} For \(L_j\asymp j^\alpha\) the persistent positive ranks are exactly the admissible integers \(r<2\alpha\), subject to initial alphabets and the original Fisher rank. A logarithmic correction \(L_j\asymp j^{r/2}(\log j)^\gamma\) on the borderline permits rank \(r\) exactly for \(\gamma>r/2\), subject to the same finite conditions.

\end{theorem}
\subsubsection{Necessity}

A centered function of \(L_j\) atoms has covariance rank at most \(L_j-1\), and the sequence of Fisher matrices decreases. Restrict to \(r\) directions with positive limiting covariance. Even if the original score has no fourth moment, truncate the restricted score at a sufficiently large fixed norm and recenter it. At each level define the surrogate \(Y_j\) as the conditional mean of the normalized sum of the truncated leaf scores given the actual output under the null. The difference from the restricted true score has uniformly small \(L^2\) norm by independence, centering and projection, so all surrogate covariance matrices \(C_j\) are bounded below by \(c1_r\) for some \(c>0\). Their fourth moments are uniformly bounded by those of the corresponding weighted sums of bounded centered vectors.

More explicitly let \(Y_0\) be the centred truncation and take its mean square error relative to the restricted score below one quarter of the smallest limiting eigenvalue on the selected subspace. Independence preserves that error under normalized replication, and conditional expectation cannot increase it. The reverse triangle inequality in each projected \(L^2\) direction gives the covariance lower bound. For the fourth moments, a weighted sum of independent copies of a centred variable \(Z\)
with \(\sum b_i^2=1\) has fourth moment
\(\sum b_i^4\E Z^4+3(1-\sum b_i^4)(\E Z^2)^2\). Sum the resulting coordinate bounds and use conditional Jensen.

Set \(T_j=\sum_i a_{ji}Y_{j-1,i}\). Given the child messages the parent uses only private randomization. Thus the conditional expectation of \(T_j\) given the parent message is \(Y_j\). In particular
\[
  \delta_j^2=\mathbb E\|T_j-Y_j\|^2
       =\operatorname{tr}(C_{j-1}-C_j),\qquad \sum_j\delta_j^2<\infty.
\]
For a centered vector of covariance \(C\), compare its law to
\(N(0,C)\) in two distances. Use the supremum of expectation
differences over real one-Lipschitz functions for \(W\), and over
functions with value, gradient and Hessian zero at the origin and
one-Lipschitz Hessian in operator norm for \(Z\). The former equals
minimum expected Euclidean distance by Kantorovich--Rubinstein
duality. Put \(Z_j=Z(Y_j)\), and enlarge the first distance to
\[
 W_j^*=\sup_{\sum b_i^2=1} W\left(\sum_i b_iY_{j,i}\right),
\]
over all finite lists and independent copies. It is finite by
the second moment bound. This enlargement lets us smooth a whole
block even when all weights are tiny.

For every normalized list of real coefficients \(b_i\),
\[
 Z\left(\sum_i b_iY_{j,i}\right)\le\sum_i|b_i|^3 Z_j .
\]
Replace summands successively by Gaussians, subtracting the quadratic
Taylor polynomial of each translated test. The removed terms cancel
by moment matching, and the remaining Hessian has Lipschitz constant
at most \(|b_i|^3\). Projection from \(T_j\) to \(Y_j\) costs
\(O(\delta_j)\) in either distance by the fourth moments and
\[
 |f(x)-f(y)|\le C(\|x\|^2+\|y\|^2)\|x-y\|
\]
for smooth tests. The change of Gaussian covariance costs the same
by adding independent noise of trace \(\delta_j^2\). Thus eventually
\[
 Z_j\le\theta Z_{j-1}+C\delta_j.
\]

Let \(c=(1-\theta^2)/2\). For a normalized sum of independent
copies of \(Y_j\), replace each by its coupled \(T_j\). The
independent centered errors give total root mean square error
\(\delta_j\). The resulting flattened list of coefficients on
copies of \(Y_{j-1}\) has squared sum one, each square at most
\(\theta^2\). Stop when the first block of squares reaches \(c\).
Its sum lies in \([c,1-c]\). Replace that block by its matching
Gaussian at cost at most \(\sqrt{1-c}\, W_{j-1}^*\). Convolving
a Lipschitz test with that Gaussian gives a bounded third derivative
uniformly, since its covariance has a fixed positive lower bound.
Indeed differentiate the test once weakly and the Gaussian twice
in \(L^1\). The remaining replacements therefore cost at most
\(C Z_{j-1}\) by the Taylor argument. Returning to covariance
\(C_j\) gives
\[
 W_j^*\le\sqrt{1-c}\,W_{j-1}^*+C(Z_{j-1}+\delta_j).
\]
Two applications of the geometric convolution bound on \(\ell^2\)
show that \(\sum_j(W_j^*)^2<\infty\).

Now couple \(T_j\) to \(G_j\sim N(0,C_{j-1})\) at mean distance
at most \(W_{j-1}^*\), sampling the Gaussian conditionally on
\(T_j\) independently of the actual kernel. Then
\[
 I_0(G_j;Y_j)\le I_0((M_{j-1,i})_i;M_j),\qquad
 \E\|G_j-Y_j\|\le W_{j-1}^*+\delta_j .
\]
The first inequality follows by data processing, since \(T_j\)
is a function of the children and \(Y_j\) a function of the
message. For finite mutual information, conditional comparison
to densities proportional to \(\exp(-t\|z-Y_j\|)\) gives
\[
 h(G_j)\le I_0(G_j;Y_j)+\log a_r-r\log t+
                    t\E\|G_j-Y_j\|,
\]
where \(a_r=\int_{\R^r}e^{-\|z\|}\,dz\).
Optimizing over \(t>0\) and using the uniform lower bound on
\(h(G_j)\) gives \(e^{-B_j/r}\ll W_{j-1}^*+\delta_j\).
This proves summability in (E7), also for discrete entropy and
cardinality bounds. At a zero information budget the message is
independent of the children under the null. Its projected score
is zero, and no subsequent level can restore it.

\subsubsection{Sufficiency}

Assume the two conditions of (E6) and fix an \(r\)-dimensional subspace on which \(J_0\) is positive definite. At the first level partition the normalized sum of the restricted scores into \(r+1\) cells with positive definite covariance of the conditional means. Such a partition exists because the law has full affine span. Choose \(r\) linearly independent support points, use disjoint sufficiently small balls around them, and assign the complement to the last cell. The first \(r\) means are linearly independent, and centering forces positive complement probability. Until some fixed \(m\), transmit one child with nonzero coefficient unchanged. The restricted score at level \(m\) is a nonzero scalar multiple of the first-level finite score. Whiten it to covariance \(1_r\). This normalized law is independent of \(m\) up to reflection.

At each later step quantize the sum of the whitened predictors with the prescribed weights, and use its conditional mean for the next predictor. The fourth moments are uniformly bounded by conditional Jensen against normalized sums of copies of the level-\(m\) whitened vector. Use \(\lfloor L_j^{1/r}\rfloor\) cells in each coordinate and the following scalar quantizer. With \(L\ge 2\) symbols use the sign and \(b=\lfloor L/2\rfloor\) uniform bins of \(|x|/(1+|x|)\). Invert the left endpoint of the bin. The absolute error is at most \((1+|x|)^2/b\) by the derivative of the inverse, also in the last bin. The fourth moment bound therefore gives mean square distortion \(O(L^{-2})\). For \(L=1\) send a constant. Coordinatewise rounding followed by joint conditional expectation costs at most \(C L_j^{-2/r}\) in trace, with \(C\) independent of \(m\). Choose \(m\) so late that this total tail is less than \(1/2\). Let \(A\) be the fixed invertible matrix whitening the restricted level-\(m\) score. At each later step the conditional mean of the unrounded sum given its bin label, computed under the null, equals \(A\) times the restricted score of the new message by the projection formula. The covariance loss at each step is positive semidefinite and its trace is the mean squared quantization error after conditional prediction. Therefore the covariance remains at least \(1_r/2\) in whitened coordinates. Undoing the fixed whitening and scalar gives positive limiting variance in every selected direction. This proves (E6).

For (E7) the budgets eventually exceed \(\log(r+1)\). On the
tail use the preceding construction with
\(L_j=\lfloor e^{B_j}\rfloor\), whose series still converges.
For the finite earlier segment make the same initial partition
and pass a child with nonzero weight at subsequent steps, but
at each such level independently erase the proposed message to
one distinguished symbol with probability \(1-\alpha_j\).
Choose \(0<\alpha_j<1/2\) so small that
\(h_{\rm bin}(\alpha_j)+\alpha_j\log(r+1)\le B_j\).
One may use a separate erasure symbol at every level, identifying
an already erased child with that symbol. The nonerased alphabet
has size at most \(r+1\) and has total mass at most
\(\alpha_j\), so the binary entropy bound applies even after
earlier erasures. Distinct informative symbols keep
positive probability, and their restricted scores are nonzero
scalar multiples of the original partition scores. Hence full
restricted rank survives this finite segment. Start the
cardinality construction on the remaining experiment, making
a fresh partition if necessary. Its discrete entropy bounds imply
the information bounds as well.

\begin{cor}\label{window}
Both criteria (E6) and (E7) remain exact if, for some fixed
positive integer \(l\) and \(\theta<1\), the weights satisfy
\[
             \prod_{i=j+1}^{j+l}\max_v|a_{iv}|\le\theta
                  \qquad\text{for all sufficiently large }j.
\]
Thus individual levels may transmit a single child unchanged.
\end{cor}
\begin{proof}
The construction used only normalization of each list, and the
window condition ensures (E2). For necessity take each residue
class of depths modulo \(l\) separately, combining \(l\) levels
into one kernel between successive depths. The scalar coefficients
are products along paths, so the sum of squares is still one
and the largest absolute value is eventually at most \(\theta\).
An output entropy or cardinality budget at a retained depth is
unchanged. For an information budget the tuple at the base of
the block, the immediate children of its final node and the
final message form a Markov chain. Thus the information from
the entire base tuple to this message is also at most the
budget at that depth. The series converges on each residue
class by Theorem~\ref{memory}, hence on their finite union.
The single-level obstructions still apply at every depth.
\end{proof}

In particular, at bounded alphabet the entire experiment becomes asymptotically uninformative for parameters in a fixed compact set. This statement concerns every bounded loss by (E3), even when a test uses a highly nonlinear function of the message.

\subsection{Local experiments on individual words}
Return to the torus, writing \(S_n\) again for the height and
\(J_n\) for the unscaled location Fisher matrix.

There is a stronger quantifier for local shift experiments. We state it separately since the global law below uses the singular measure. Write \(\Delta\) for the Le Cam distance, the larger of the two minimal uniform total variation errors for simulation by a parameter-independent randomized map.
\begin{prop}\label{local}
For a torus location source differentiable in quadratic mean at zero, with its tag observed, fix any infinite sign word. Put \(t_n=2^{-S_n/2}\). On each compact \(C\subset\R^d\),
\[
 \Delta\big((\cL(X_n+t_n h,w_n))_{h\in C},
                 (N(J_*h,J_*))_{h\in C}\big)\longrightarrow0,
 \qquad J_*=\lim_n t_n^2J_n .
\]
If \(S_n\) has a bounded-above subsequence, \(J_*=0\).
\end{prop}
\begin{proof}
Apply Theorem~\ref{gaussian} to the location experiments. Its scalar version combines independent copies at weights whose squares sum to one, then applies a parameter-independent observation. The largest product of weights from each fixed earlier level to level \(n\) must tend to zero. A minus step takes the two weights \(1/\sqrt2,1/\sqrt2\) and observes the sum. A plus step takes \(-1/\sqrt2,1/\sqrt2\) and observes the second input and the sum. In the latter the shifts cancel in the revealed sum. Both operations preserve all earlier tags. Thus the product magnitude from depth \(m\) is \(2^{-(n-m)/2}\), and the Fisher matrix for \(h\) is \(t_n^2J_n\). The theorem yields the asserted comparison, also at singular covariance.

If a subsequence has constant height, the local parameter has a fixed full-rank lattice of periods along it. Each such period must act trivially on the Gaussian shift by simulation on two-point sets, so \(J_*\) vanishes. Otherwise along a further subsequence \(S_n\to-\infty\). The periods \(t_n^{-1}\Z^d\) then approximate every vector. The uniform simulation on a compact ball and continuity in total variation of the Gaussian shift on its fixed range give the same conclusion.
\end{proof}
The smoothing assumption of Theorem~\ref{space} implies quadratic mean differentiability by the Gaussian location model followed by a parameter-independent observation. Proposition~\ref{local} controls decisions under local translations. To recover the global posterior one must also locate the separated components and their weights.

\section{The full posterior on a singular branch}
\begin{theorem}\label{packets}
Assume the Gaussian smoothing hypothesis of Theorem~\ref{space} and use the coordinates of Section 6. Write \(J\) for the positive definite first \(r\) by \(r\) block of the limiting normalized Fisher matrix. For almost every escaping branch there is a \emph{fixed finite subgroup} \(H\) of the active torus \(\mathbb T^r\) such that, with \(G\) a standard \(r\)-dimensional real Gaussian,
\begin{equation}
  \mathbb E_w\inf_{a\in\mathbb T^r}
  \operatorname{TV}\left(P_{n,w},\,
       \mathcal L(a+U_H+t_n J^{-1/2}G)\otimes m_{\mathbb T^{d-r}}\right)
                  \longrightarrow0. \tag{8}
\end{equation}
Here \(U_H\) is uniform on \(H\). Gaussian addition is modulo the integer lattice, the two noises are independent, and \(w\) denotes the tag at depth \(n\). The centres can be selected measurably up to arbitrary positive error by a countable dense list. The intercept of the full deficit is
\begin{equation}
      \lim_n(I_n-rbS_n)=
          \tfrac12\log\det J-\tfrac r2\log(2\pi e)-\log|H|. \tag{9}
\end{equation}
\end{theorem}
The trivial active space case is (4). Throughout the proof we keep
one escaping branch where (1)--(4) hold and \(g_n\to br\).
The subgroup in (8) may depend on the branch. It is common to
all tags and independent of the depth. The translates in (8)
may depend on both.

\subsection{The conditional Hessian becomes constant}

Let \(A_n=t_n^2\nabla^2\log f_{n,w}(X_n)\), with the original full density in the adapted system. Its expectation is \(-t_n^2J_n\) by integration by parts. Put \(Z_i=t_n\nabla\log f_{n,w_i}(X_i)\) on two independent copies. A plus step gives \(A_{n+1}=(A_n^{(1)}+A_n^{(2)})/2\). A minus step, given the sum and the two tags, gives
\[
 A_{n+1}=\mathbb E[(A_n^{(1)}+A_n^{(2)})/2\mid\text{sum,tags}]
       +\operatorname{Cov}((Z_1+Z_2)/\sqrt2\mid\text{sum,tags}).
\]
Differentiate the convolution twice, moving each input by half of the requested translation. The trace expectation of the last positive matrix is exactly the trace decrease of normalized Fisher information. It tends to zero along the minus steps. It has bounded third moment by the normalized Gaussian score bounds, so it tends to zero in mean square. Thus the root mean squared Hilbert--Schmidt deviation of \(A_n\) from its mean at the next step is at most its present value divided by \(\sqrt2\), plus \(o(1)\). This proves mean-square convergence to \(-J_\infty\).

Write \(f\) now for the active marginal. Its normalized log Hessian converges in probability under the tagged active law to \(-J\). To justify marginalization, subtract the marginal times Haar from the full density. Its mean absolute integral tends to zero by (4). Its derivatives of orders one and two also tend to zero in mean absolute integral after scaling by the corresponding powers of \(t_n\), by difference quotients at step \(\delta t_n\) and the uniform scaled derivative bounds up to order three. For order two one may use centred second differences in the coordinate and pairwise sum directions. Under the full law, dividing those differences of densities or derivatives by the full density gives convergence in probability to zero. The marginal-to-full density ratio tends to one in probability. Dividing by that ratio and using tightness of the full normalized derivative ratios transfers the log Hessian assertion to the marginal.

\subsection{Locating the separated packets}

Abbreviate \(t=t_n\) and denote the active variable by \(X\). Its mean tagged differential entropy is \(r\log t+O_\omega(1)\). Any translated cubical torus grid of side at least \(t\) and reciprocal integral size has cell label \(I\) satisfying
\begin{equation}
                         H(I\mid w)\le C_\omega. \tag{8a}
\end{equation}
Indeed observe \(X+tG\) modulo one. The information is bounded since its entropy differs from that of \(X\) by at most a constant by the heat-flow estimate in Section 6, and the wrapped noise has entropy at least \(r\log t-O(1)\) by its supremum bound. Given the observation, the cell correction has bounded entropy by Gaussian rounding. Use a signed integer error in each coordinate of magnitude at most \(1+|G_i|\) before reducing modulo the grid size.

Start from any subsequence and pass to a further one. For two draws \(X\) and \(X'\) independently from the \emph{same} tag, the distribution functions of \(\operatorname{dist}(X,X')/t\) converge at every positive integer along a diagonal subsequence. Choose integers \(L_n\to\infty\) sufficiently slowly with \(t L_n\to0\) so that
\[
    \lim_{R\to\infty}\limsup_n
        \Pr(Rt<\operatorname{dist}(X,X')\le 3\sqrt r L_n t)=0 .
\]
For instance require convergence within \(1/L_n\) at the integer ceiling of the upper rescaled endpoint. Take a grid of side between \(L_n t\) and \(2L_n t\), with a deterministic shift giving probability \(o(1)\) within \(\sqrt{L_n}t\) of any face, by averaging shifts.

For the random conditional cell law, two independent draws given the tag and cell have tight rescaled separation. Indeed the probability that the occupied cell has conditional weight below \(\epsilon\) is at most \(C_\omega/\log(1/\epsilon)\) by (8a). On the remaining cells the conditional-pair mass of an event inside a common cell is at most \(1/\epsilon\) times its original same-tag pair mass. This proves tightness. There are centres for these cell laws with tight rescaled distances in the averaged sense. One may use the normalized coordinate medians in an unwrapped cell. If an input is farther than \(R\) from a median in one coordinate, an independent draw is at least that far from it with probability at least half. Therefore in an independent pair with sum \(S\), given both tags and the first label, one predicts the second label with error \(o(1)\) by subtracting the first centre from \(S\). The number of possible labels given those data is bounded by \(3^r\), even on error, so
\[
                    H(I_2\mid S,I_1,w_1,w_2)=o(1).
\]

Let \(q_n\) be the active projected jump. It tends to \(rb\) by Section 5. Given both cell labels, ordinary Euclidean EPI applies without loss because the sum of any two such cells has coordinate widths less than one. Thus
\[
 q_n\ge rb-H(I\mid w)+\mathcal I(S;I_1,I_2\mid w_1,w_2)
       =rb+\mathcal I(S;I_1\mid w_1,w_2)-o(1).
\]
Since \(q_n\to rb\), the last information tends to zero, also with the slots interchanged.

\subsection{The law in each occupied cell}

In mean over tag and cell the conditional law is within \(o(1)\) in TV of a translated Gaussian of covariance \(t^2J^{-1}\), wrapped after scaling. Here are details of the compactness step.

If the assertion fails, retain cell laws with best error bounded below by a fixed positive number and with joint probability bounded below. By (8a) restrict to weights bounded below. The scaled laws centred at the medians can be chosen uniformly tight on a sequence of such cells. For tail tolerances \(2^{-j}\) take radii making the mean tail below a sufficiently small constant times \(2^{-2j}\), and use Markov and the union bound. Uniform tightness of the averaged distributions follows from the preceding proof including the finitely many early terms. Choose the cells also with vanishing conditional probability near faces and vanishing conditional expectation of the normalized Hessian error truncated at one. This is possible by Section 8.1 and the grid choice. The median then has rescaled distance tending to infinity from all faces, because in any coordinate at least half the conditional mass lies on either side of a median.

On fixed compact sets of these rescaled coordinates the densities and all derivatives are bounded by the initial Gaussian convolution bounds divided by the lower bound on cell weight. Explicitly the scaled suprema of derivatives follow by summing the polynomial times Gaussian series of the wrapped kernel. Take a locally twice continuously differentiable limit by compactness, with unit integral by tightness. On its positivity set the log Hessian is identically \(-J\), by the conditional error bound. On a nonempty connected component the density is thus the exponential of a negative definite quadratic polynomial. It cannot tend to zero at a finite boundary point, so the component is all of Euclidean space. This is a translated Gaussian. Tightness and local uniform convergence give convergence in TV, a contradiction.

Thus, for each tag we may replace its law up to vanishing \emph{mean} TV error by
\[
             \sum_i p_{w,i}\,G_t(\cdot-a_{w,i}),
\]
where \(G_t\) denotes the wrapped Gaussian of covariance \(t^2J^{-1}\) and the weights are the genuine cell probabilities. Every fixed positive-weight threshold sees centres mutually separated by distances diverging in units of \(t\), outside a set of tags of vanishing probability. Indeed their Gaussian laws have vanishing mass outside their cells and in the strips at the faces. In making this assertion take near-optimal centres with TV errors tending to zero.

\subsection{The centres form one subgroup}

Write \(\nu_w=\sum_i p_{w,i}\delta_{a_{w,i}}\). The vanishing information in Section 8.2 and Pinsker show
\begin{equation}
  \mathbb E_{w,v;i,i'}
    \operatorname{TV}\big((\nu_v*G_{\sqrt2 t})+a_{w,i},
                       (\nu_v*G_{\sqrt2 t})+a_{w,i'}\big)=o(1), \tag{8b}
\end{equation}
where \(w,v\) are independent and \(i,i'\) are resampled from the same \(w\). Indeed the two conditional sum laws with first label given are both close on average to the law with that label forgotten. Replacing the two cell laws by their Gaussian models costs at most the sum of their mean errors. The reverse comparison holds as well.

We detail the finite matching argument. All selections of good tags below can use a single scalar error. In addition to the mean cell approximation error, include the probability of being near a cell face and the indicators of failure of separation by \(m t\) among weights at least \(1/m\), summed with coefficients \(2^{-m}\) over positive integers \(m\). Its expectation tends to zero by dominated convergence. Thus tags with this error tending to zero satisfy the required separation for every fixed positive weight threshold. Order the weights of each tag decreasingly. For a sequence of pairs of tags with both entropies bounded, with the two errors (8b) tending to zero at those tags, and with the preceding separation and cell conclusions, take a subsequence so each ordered weight converges. The limiting weights sum to one since the mass after index \(m\) is at most the entropy divided by \(\log m\). Each difference of centres with positive limiting weights on the first list translates the second list into itself, matching centres up to \(o(t)\) and preserving limiting weights. To check this, look on bounded rescaled balls around a positive-weight translated centre. On either list only one positive limiting index can occur at bounded distance. The tail beyond \(m\) can be made arbitrarily small. Passing to subsequences for the rescaled displacements, equality of the two limiting Gaussian profiles in TV forces the same weight and displacement zero. Apply also the inverse translation. The assertion holds in both directions.

For any fixed maximal-weight atom of the second list the differences of the first list from its initial atom must carry it to distinct atoms of the same maximal weight. There are only finitely many, so both limiting supports are finite. In the group of sequences of torus points modulo sequences of distance \(o(t)\) from zero, these two finite supports are invariant under each other's difference groups. Indeed if \(D_1,D_2\) are the respective difference groups and \(A_1,A_2\) the supports, then \(A_1+D_2=A_1\) implies \(D_2\subseteq D_1\), and conversely. Translation of a fixed support point embeds the common group into the finite support. Each support is contained in the coset of that point by definition of the difference group, and invariance gives the reverse inclusion and uniform weights. To realize the common group at finite \(n\), multiply each of its displacements by the group order \(m\). The result is \(o(t)\) from zero, so round the displacement to the nearest \(m\)-torsion point with error \(o(t)\). The group operations then hold exactly by discreteness. Distinct slots stay distinct by separation. Pass to a subsequence to fix this finite subgroup.

To obtain one subgroup for the entire tag population, first choose a reference tag at each \(n\) with entropy at most \(4(C_\omega+1)\), with all mean errors just described tending to zero, and with the sum of both conditional errors in (8b) averaged over the partner tending to zero. Markov's inequality permits the choice. Choose a partner with bounded entropy and both errors vanishing as well. The pair argument gives a fixed \(H\) on a subsequence. If the population mean distance to translates of \(U_H*G_t\) does not tend to zero, choose instead a partner on the offending positive fraction with entropy bounded by a larger fixed constant and all errors vanishing. The same argument forces the same \(H\) because the first list is unchanged. This is a contradiction.

The order of \(H\) is bounded by \(\exp(4(C_\omega+1))\) by the entropy of the reference tag. Thus there are only finitely many possibilities on \emph{all} subsequences, and the best population fit over this finite family tends to zero. A change to a different subgroup cannot occur at a late step. The minus transform of translated models with the same \(H\) has exactly that subgroup at width \(\sqrt2 t\). For the plus step the Gaussian difference is independent of the Gaussian sum and the second finite uniform is independent of the finite sum. After undoing the two known centres, choose the closest lift of a subgroup point to a real representative of the observed sum. The lifted subgroup is discrete. The probability of a decoding error is bounded by the probability that the real Gaussian sum exceeds half its minimum spacing, hence tends to zero. This also covers a singleton subgroup, using the period lattice. Conditional on the exact latent sum, the second real Gaussian has mean half that sum and covariance \(t^2J^{-1}/2\). Averaging the conditional mixture over the observed sum bounds the error of using just the decoded component by the unconditional decoding error. This gives a translate of the same model at width \(t/\sqrt2\) in mean TV. The complementary Haar coordinates stay Haar. A mean TV error \(\epsilon\) changes the two-input joint law by at most \(2\epsilon\) and the mean conditional error by at most \(4\epsilon\) by disintegration and the marginal inequality. Different finite subgroups in the list stay a positive TV distance apart even after translations, by weak limits and compactness of the torus. Thus the best \(H\) stabilizes. Together with (4) this proves (8).

\subsection{Recovering the intercept without assuming entropy continuity}

Let \(c_H=\log|H|+h(N(0,J^{-1}))\), with \(h\) differential entropy. At each tag restrict to disjoint neighbourhoods of the fitted centres of radius \(R_n t\), using \(R_n\to\infty\) sufficiently slowly. The mean tail probability \(p\) tends to zero. In the units where entropy is measured minus \(r\log t\), the core-conditional entropy weighted by the core probability tends to \(c_H\). The same quantity for the two-core sum tends to \(c_H+rb\). For fixed large \(R\) these statements with truncated Gaussians follow from (8) by continuity on bounded densities on the finite union of bounded rescaled balls. More explicitly use the subprobability densities on those balls, bounded uniformly after rescaling, and add their mass times the log of their mass to obtain weighted conditional entropy. Convolution on the finite centre group times Euclidean space is exact on the truncated cores for sufficiently small \(t\). Gaussian truncations have convergent entropies, including their sums by the Gaussian envelope. Take a diagonal choice of radii.

Write \(T\) for the mean weighted tail entropy in the same units. If the tail probability at a given tag is \(p_w\), the conditional rescaled density is at most \(C/p_w\). Thus \(T\ge-p\log C+\E[p_w\log p_w]\ge-p\log C+p\log p\), with the usual zero convention. By (3) and the core calculation it is bounded and converges. The full centred entropy in these units is \(c_H+T+o(1)\). Conditioning on both input flags gives a lower bound for the sum entropy of
\[
                  c_H+rb+2(1-p)T+p T+o(1),
\]
since a sum has at least the entropy of either independent operand, and on two tails we may use the first. As the projected jump tends to \(rb\) this forces \(T\to0\). The identity (9) now follows by (4). This tail step is needed because small TV alone would not give (9). This completes the proof of Theorem~\ref{packets}.

\subsection{The exact range of unwrapped Gaussian comparison}

The packet theorem gives a uniform experiment on the whole group.
Write \(P\) for projection to the active coordinates. At depth
\(n\) observe the tag together with the posterior draw translated
by a parameter \(v\in\T^d\). Uniformly over the full parameter
torus this experiment has Le Cam distance \(o(1)\) from observing
\[
             Pv+t_n J^{-1/2}G\pmod H
                   \quad\text{on }\T^r/H.
\]
Indeed subtract a measurable fitted centre and forget the tag
and the complementary coordinates. For the reverse kernel draw
a fresh tag with its original law, lift the quotient point uniformly
among its \(H\)-translates, add back the fitted centre and supply
independent complementary Haar noise. Each error is at most the
mean error in (8) plus the fitting tolerance, by translation
invariance. For rank zero the experiment is asymptotically trivial.

\begin{cor}\label{alias}
Let \(r>0\), \(L=\{z\in\R^r:z\bmod\Z^r\in H\}\), and
\(\|x\|_J^2=x^tJx\). For arbitrary nonempty parameter sets
\(K_n\subset\R^r\), consider the active translations \(t_n h\),
\(h\in K_n\). Along every escaping branch satisfying (8), their experiments
are asymptotically equivalent to observing \(h+J^{-1/2}G\) on
\(\R^r\) if and only if
\[
 \inf_{h,h'\in K_n,\ 0\ne z\in L}
          \|h-h'-z/t_n\|_J\longrightarrow\infty .
\]
In particular for balls of radius \(R_n\) in this norm the
criterion is \(\min_{0\ne z\in L}\|z\|_J/t_n-2R_n\to\infty\).
\end{cor}
\begin{proof}
After rescaling, the group experiment observes the Gaussian
modulo \(L/t_n\). Reduction is exact. For the reverse direction
choose a lift whose distance to \(K_n\) is within one of the
infimum over the lifts. This is measurable by a fundamental
domain and an enumeration, since distance to a nonempty set is
continuous. If the displayed infimum is \(b_n\), the true lift
is selected whenever \(2\|J^{-1/2}G\|_J+1<b_n\), by the triangle
inequality. This proves uniform sufficiency.

If the criterion fails, along a subsequence take two parameters
whose difference is within bounded distance of a nonzero lattice
period. Their separation tends to infinity since \(t_n\to0\).
Thus their real Gaussian laws have total variation tending to one.
The reduced laws have total variation bounded away from one, by
first shifting one parameter by that period and then reducing.
A simulation kernel cannot increase total variation. This proves
necessity and the ball assertion follows by taking differences.
\end{proof}

\section{The joint finite and continuous boundary}
\begin{theorem}\label{mixed} Theorems~\ref{space} and~\ref{packets} have a mixed version on \(F\times\mathbb T^d\) for finite abelian \(F\). In (3) and (4) include the finite factor in the projection. In (8) the packets are indexed by a subgroup of \(F\times\T^r\) and (9) gains \(\log|F|\).\end{theorem}
\begin{proof} For (1), project to the indicated torus coordinates retaining the full tags. Adding \(F\) to the observed projection changes a deficit by at most \(\log|F|\). In the smooth case the flag proof of \cite{I} already includes \(F\) first. The proofs in Sections 2 and 3 still apply. The projection to the torus still has jump at most the full jump and the stopped bound in (5) increases by at most \(\log|F|\). For general finite-deficit sources use the same in-place smoothing and summable approximation. In (2) take the score in the torus coordinates of the density conditional also on the current \(F\)-value. In (3) and (4) include \(F\) first in each prefix. To see the lower jump bound (7), the finite prefix jump is nonnegative and all active conditional circle deficits still have full slope. The complementary fibre in (4) is connected. The score proof then uses Haar on the finite factor as reference, adding at most \(\log|F|\) to the entropy upper bound in Section 6.

In (8) the finite subgroup \(H\) now lies in \(F\times\mathbb T^r\), the centres belong to that same group, and the Gaussian is added only in the real directions. To verify the argument, partition the active space into individual finite labels times the cells of Section 8.2. The entropy bound grows by at most \(\log|F|\), the second finite label is recovered exactly given the sum and the first label, and EPI on each pair of cells is the same Euclidean inequality. For the compactness argument use counting measure on \(F\) and Haar on the torus. Neighbourhoods never cross finite labels and approximate torsion points round in the torus with the finite label unchanged. Thus the group matching, stabilization and entropy comparison all hold, with intercept for full deficit
\begin{equation}
   \lim_n(I_n-rbS_n)
      =\log|F|+\tfrac12\log\det J-\tfrac r2\log(2\pi e)-\log|H|. \tag{10}
\end{equation}
At \(r=0\) the same conclusion follows from the sharp inverse and stabilization. Indeed \(g_n\to0\) by the convergence argument of Section 5 with the finite prefix, and the subgroup prediction stabilizes as in \cite{I}. All finite dual subgroups lie on the finite factor.

\end{proof}
\subsection{Unwrapping with an observed finite coordinate}
The finite coordinate can distinguish translations that coincide
after projection to the torus. For \(r>0\) put
\[
 H_{\rm c}=\{z\in\T^r:(0,z)\in H\},\qquad
 L_{\rm c}=\{z\in\R^r:z\bmod\Z^r\in H_{\rm c}\}.
\]
For shifts \((0,t_n h)\) in the active coordinates, the criterion
of Corollary~\ref{alias} holds with \(L_{\rm c}\) in place of \(L\).
Indeed, after subtracting the fitted centre in the mixed model,
the observed finite coordinate \(f\) is uniform on the projection
of \(H\) to \(F\), independently of the parameter. Choose a partner
\(z_f\) with \((f,z_f)\in H\). Conditional on \(f\), subtracting
\(z_f\) leaves the translated Gaussian with independent uniform
noise on \(H_{\rm c}\). Conversely, sample \(f\) and add \(z_f\)
back. These two kernels are exact on the fitted model and the
mean error in (8) is uniform under translations.

For instance, take \(F=\Z/q\Z\) and
\(H=\{(j,j/q):j\in\Z/q\Z\}\) in \(F\times\T\).
Observing the finite coordinate gives \(L_{\rm c}=\Z\).
Discarding it gives period lattice \(q^{-1}\Z\).
Thus the radii at which wrapping becomes detectable differ by
a factor of \(q\) in their leading terms.

\subsection{Exact integration of rational projections}

For primitive \(V\) write \(B_{F,V}\) for the full-history deficit of \(F\) together with \(V\), and \(e_{F,V}(n)\) for the information the full sum supplies about the second projected input beyond the projected sum, given both tags. Then
\begin{equation}
 B_{F,V}(0)+\tfrac12\sum_{n\ge0}\mathbb E_{\mathbb P}e_{F,V}(n)
       =\mathbb E_{\mathbb P}\log|\Lambda|
          +b\int\dim(V\cap W)\,d\mu. \tag{11}
\end{equation}
The left side equals the limit of the increasing means of the prefix deficits, by the two-child chain rule. On survival at height \(k\) use the change of measure as in \cite{I}, with convergence in \(L^1(\mu_k)\) by domination by the full ratios. On the killed part the nonnegative excess over the \(F\)-only deficit has mean at most the full deficit on that part minus the \(F\)-only contribution. The full killed expectation tends to \(Q(E_k^c)\) by continuity of the finite branch measure \(Q\). The \(F\)-only expectation there tends to the expectation of the fair terminal log order by bounded convergence and fair recurrence. Their difference tends to zero as \(k\) tends to infinity by the decomposition of \(Q\). This proves (11). In particular
\begin{equation}
 I_0-B_{F,V}(0)=
 b\int \big(r-\dim(V\cap W)\big)\,d\mu
                +\tfrac12\sum_n\mathbb E e_{F,V}(n).
 \tag{12}
\end{equation}
The last term measures, at each node with the full past given,
the extra information supplied by the full sum beyond the
projected sum.

\subsection{Pairing two experiments and the mixed entries of the metric}

For independent heat-smoothed sources \(U\) and \(V\) on the same torus, use the same branch signs and independent input data. The joint posterior factors. Its normalized Fisher matrix is block diagonal, so the active space of the product is \(W_U\oplus W_V\). The intersection with the diagonal has dimension \(\dim(W_U\cap W_V)\). Apply (11) in the product to the diagonal frequency space for \(U+V\). With \(d_+(U,V)=(I_U+I_V)/2-I_{U+V}\) one gets
\begin{equation}
 2d_+(U,V)=
 b\int\big(\dim W_U+\dim W_V-2\dim(W_U\cap W_V)\big)\,d\mu
                     +\sum_n\mathbb E e_{\rm sum}(n). \tag{13}
\end{equation}
The \(e\) term uses the full earlier outputs of both processes, with the current sum of the two operands as the projection. For independent copies of the same source its sum is \(2g\). For subtraction reflect the second input with its tags. This is the continuous analogue of the quotient-error accounting retaining the alignment term.

Moreover in the active primitive coordinates one can recover the precision matrix by scalar translation tests. Define overlap as one minus TV and write \(\Phi\) for the standard normal distribution function. For displacement \(t_n v\), mean overlap tends to
\begin{equation}
                      2\Phi(-\sqrt{v^t Jv}/2) . \tag{14}
\end{equation}
Indeed (8) makes an error at most twice the mean TV discrepancy. For a finite subgroup its packets separate, leaving the ordinary Gaussian overlap, obtained by bisecting the line of centres in whitened coordinates. This works also for the mixed group, with zero displacement on \(F\). Formula (14) determines the precision \(J\), hence its inverse. Testing basis vectors and their sums recovers all entries and uses the same branch for all tests. For an integral row matrix \(A\) giving an observed active quotient, the within-packet covariance after rescaling is \(AJ^{-1}A^t\). This row formula applies to the Euclidean fluctuations. A rational row by itself need not define a torus map.

\section{Application to finite sum tables}
Let \(A\subset F\) be nonempty with \(|2A|=K|A|\), \(X\) uniform on \(A\). Use any simultaneous torus label \(f:A\to\mathbb T^d\) satisfying \(f(x)+f(y)=f(x')+f(y')\) on all original equal sums. These equations can be imposed on the literal finite presentation, even for readings not defined on the physical group. Start the transform on
\[
                        (X, f(X)+N),
\]
where \(N\) is independent nondegenerate wrapped Gaussian noise. This construction needs no supplied progression. The identities at the root are
\[
 I_0=\log(|F|/|A|)+D(N\Vert m),\quad
 g_0=H(X+X')-H(X)+g_N\le\log K+bd .
\]
The conditional sum is exactly a translate of the summed noise. The noise jump bound follows by wrapping the corresponding pair of independent Euclidean Gaussians and using data processing. With approximate additive labels the additional cost is at most \(H(f(X)+f(X')\mid X+X')\), by revealing the label sum.

The entire continuous input cost, for each such label and each precision, therefore has the measured split
\begin{equation}
 D(N\Vert m)=b\int\operatorname{rank}J_\infty\,d\mu+
             \tfrac12\sum_n\mathbb E e_{F,0}(n), \tag{15}
\end{equation}
by (12). The term at depth zero vanishes for exact labels. Higher terms can still contribute. Formula (15) keeps the finite output with the torus during polarization, which is essential to retain the group \(H\) in (10).

\subsection{A homomorphism into the finite factor} For any learned pair \((H,J)\) from (8) on the mixed source, let \(H_0=\{x:(x,0)\in H\}\), \(D=\operatorname{pr}_{\mathbb T^r}H\) and
\[
              L=\{z\in\mathbb R^r:z\bmod\mathbb Z^r\in D\}.
\]
This is a full lattice containing \(\mathbb Z^r\) with index \(|D|\) over it. For each basis vector choose any partner in \(F\) supplied by \(H\). Extend linearly over the integers to \(\phi:L\to F\). The class of \(\phi(z)\) modulo \(H_0\) is intrinsic. For every \(a>0\) put
\[
  p_a=\mathcal L(U_{H_0}+\phi(Z_a)),\qquad
  \Pr(Z_a=z)\propto\exp(-z^tJ z/(2a^2)).
\]
This construction gives exactly the finite-coordinate distribution at continuous position zero of the centred model \(U_H+(0,aJ^{-1/2}G)\), using its continuous density to disintegrate. Indeed each torus residue in \(D\) has exactly \(|H_0|\) partners, and its wrapped Gaussian density at zero sums the displayed weights on that lattice coset. Independence of the chosen lifts is automatic. This establishes a physical return map and metric, without a scalar-coordinate index assumption. Its rank is at most \(d\) and its dual heat increment is at most \(d\log2/2\) by Poisson.

\subsection{An open selection problem}
Even for \(d=O(\log(2K))\), a further condition is needed to deduce a polynomial covering bound by this method. One would like to choose labels, smoothing, branches and scales so that, with \(n=|A|\),
\begin{equation}
   \mathbb E\|p_a\|_2^2\le (2K)^{O(1)}/n,\qquad
   \mathbb E\,n^{-1}\sum_{x,y\in A}p_a(x-y)\ge (2K)^{-O(1)}
 \tag{16}
\end{equation}
under one probability law on those choices. There is no uniform probability distribution on the infinite measure \(\mu\). One can restrict to \(\mu_k/k\) or use other measured selections. Neither the agreement of the polarized overlap in (14) nor the integrated rank identity (15) proves (16). Equations (1)--(15) are a structural result and (16) remains a selection problem.

\subsection{Testing overlap from a single sample}
Theorem 1.3 of \cite{Sample} gives a sparse measure approximating
all Freiman phases while matching second moments exactly. For
the overlap test we can use the empirical measure itself. The
following argument also gives a failure probability and allows
the labels to be chosen after sampling.

\begin{prop}\label{empirical}
Let \(\nu_m\) be the empirical measure of \(m\) independent
uniform draws from \(A\). For any integer \(k\ge1\) and
\(\epsilon>0\),
\[
 \Pr\left\{\sup_{f:A\to\T\ {\rm Freiman}}
  \left|\E_{\nu_m}e^{2\pi i f}-\E_{U_A}e^{2\pi i f}\right|
              >\epsilon\right\}
 \le n\left(\frac{C K k}{m\epsilon^2}\right)^k .
\]
Here a Freiman map preserves every equality of two pair sums.
In particular \(m\ge C' K\log(2n/\delta)/\epsilon^2\) suffices
for success with probability at least \(1-\delta\), for \(0<\delta<1\).
\end{prop}
\begin{proof}
In the free abelian group on \(A\), quotient by all relations
\([x]+[y]-[x']-[y']\) with \(x+y=x'+y'\). Write \(B\) for the
images of the generators. Evaluation in \(F\) gives \(|B|=n\)
and \(|2B|=Kn\), since distinct original sums stay distinct.
The restrictions of characters to \(B\) are exactly the phases
in the supremum. On the compact dual, let \(P\) be the Fourier
transform of \(\nu_m-U_A\) transported to \(B\), with Haar
probability as reference measure. Since \(P^k\) has Fourier
support of size at most \(|kB|\), Cauchy--Schwarz and Parseval give
\[
 \|P\|_\infty^{2k}\le |kB|\int |P|^{2k}
                  \le n K^k\int |P|^{2k}.
\]
The last estimate is the finite Pl\"unnecke--Ruzsa inequality
\cite[Corollary 6.28]{TV}. At a fixed character \(P\) is the
centred empirical average of unit complex numbers. Hoeffding's
inequality on the real and imaginary parts gives
\(\Pr\{|P|>u\}\le4e^{-mu^2/4}\). Integration gives
\(\E|P|^{2k}\le4k!(4/m)^k\).
Take expectations in the display and apply Markov's inequality.
For the last assertion take \(k=\lceil\log(2n/\delta)\rceil\).
\end{proof}

The laws \(p_a\) have nonnegative Fourier transform by Poisson summation on the lattice followed by evaluation and the subgroup factor. If a probability \(\nu\) on \(A\) differs from \(U_A\) by at most \(\epsilon\) at every Fourier coefficient, write
\[
  Q_\nu(q)=n\sum_{x,y}\nu(x)\nu(y)q(x-y),\qquad
  B=n\E\|p_a\|_2^2 .
\]
Then
\[
 \big(\E Q_{U_A}(p_a)\big)^2-2\epsilon B
 \le \E Q_\nu(p_a*\widetilde p_a)
 \le \E Q_{U_A}(p_a)+2\epsilon B,
\]
where the tilde denotes reflection. To see this, integrate first against the probability density \(n|\widehat U_A|^2\) on the dual. Squaring \(\widehat p_a\) decreases it and Jensen bounds the resulting mean below by the square of the original mean. Replacing the density by \(n|\widehat\nu|^2\) changes the latter integral by at most \(2\epsilon n\|p_a\|_2^2\). Take expectations once more. Every character of \(F\) restricts to a Freiman phase, so Proposition~\ref{empirical} controls this test simultaneously for all choices of the labels and smoothing. The selection question in (16) remains open.

\begin{prop}
Suppose a probability on the choices above satisfies (16), with \(d\le C\log(2K)\) on its support. Then \(A\) is covered by polynomially many translates of one \(2\)-proper symmetric convex coset progression of rank \(O(\log(2K))\) and doubled parameter count at most \(n\).
\end{prop}
\begin{proof}
Write \(c=\E\|p_a\|_2^2\) and \(\beta=\E Q_{U_A}(p_a)\). Since \(0\le Q_{U_A}(p_a)\le1\), the event \(Q_{U_A}(p_a)\ge\beta/2\) has probability at least \(\beta/2\). The event \(\|p_a\|_2^2>4c/\beta\) has probability at most \(\beta/4\). Fix a choice passing both tests. Averaging over \(y\in A\) gives a translate \(A-y\) of mass at least \(\beta/2\) for the selected law. This law is the convolution of uniform subgroup noise with an image of a centred lattice Gaussian, using the lattice \(J^{1/2}L/(\sqrt{2\pi}a)\) in unit-width coordinates. Its dual heat increment is at most \(d\log(2)/2\) by Gaussian dilation. Apply the mixed-law criterion \cite[Theorem 5.1 and Corollary 4.1]{Collision}. The total logarithmic cost is \(O(\log(2K))\), since \(nc\) and \(1/\beta\) are polynomial in \(2K\).
\end{proof}
This implication uses the two bounds from one probability on the choices. The boundary decomposition alone specifies neither that probability nor a lower bound for its average overlap.

\begingroup\raggedright

\endgroup
\end{document}